\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,enumitem}
\usepackage{xcolor,tikz,fancyhdr}
\usepackage{caption}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,49,69}
\definecolor{ocean}{RGB}{0,98,117}
\definecolor{rust}{RGB}{177,67,31}
\hypersetup{pdftitle={Finite projection-area data for constant-width bodies with polynomial support functions},
 pdfauthor={Yuji Onoda},colorlinks=true,urlcolor=ocean,linkcolor=ocean,citecolor=ocean}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=2pt,topsep=3pt}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\begin{document}
\thispagestyle{plain}
\begin{center}
 {\Large\bfseries\color{ink}Finite projection-area data for constant-width bodies\\[3pt]
 with polynomial support functions\par}
 \vspace{11pt}
 {\large Yuji Onoda\par}
 \vspace{4pt}{\small 17 December 2026\par}
\end{center}
\begin{abstract}
How many orthogonal projection areas determine a convex body of constant
width in three dimensions? We fix a finite set of odd degrees greater
than one and assume that, up to translation, the support function is a
constant plus a sum of spherical harmonics of these degrees. For a
single degree $\ell$ we characterize the viewing latitudes that permit
recovery. At every such latitude, any $4\ell+1$ distinct views suffice
for known width and every choice of $4\ell$ fails. With unknown width the same counts apply
if we add one reference view satisfying an explicit condition.
Without a reference view, an ambiguity remains for axial harmonics. Between the equator and the pole there
are no exceptional heights in degree three and exactly thirteen in degree
five. The proof of necessity uses the degree of a normalized bilinear map.
For a fixed set of degrees with harmonic space of real dimension $d$,
the sharp thresholds for recovery from almost every configuration are
$2d-1$ views for known width and $2d$ for unknown width. Below each
threshold a nonempty open set of configurations fails. Recovery is up
to translation and point reflection.
\end{abstract}

\section{The measurement problem}

A camera records a single number for each viewing axis, the area of the
orthogonal shadow. How many such numbers determine the body? For a
convex body $K\subset\mathbb R^3$ with nonempty interior, write
\[
 h_K(u)=\max_{x\in K}x\cdot u,\qquad
 b_K(n)=\pi^{-1}\operatorname{area}(K\mid n^\perp),\qquad u,n\in S^2 .
\]
The normalized brightness $b_K$ is even. We identify $K$ with $a+K$
and $a-K$ for any $a\in\mathbb R^3$. The viewing axes are labelled
and fixed, so rotations of the body can change the data. A configuration
\emph{determines} a model if every pair of members giving the same data
is equivalent in this sense. Failure means there exists an inequivalent
pair, which may depend on the configuration.

Consider first the class $\mathcal C$ in which each planar shadow has
a rotational symmetry of finite order at least three. The centre and order
may depend on the plane. Earlier work \cite{Onoda} classified the
directions giving circular shadows and gave a sharp lower bound on
volume in this class. Here we prescribe the directions in advance and
ask whether the measured areas recover the entire body.
By \cite[Proposition~4]{Onoda}, these bodies
have support $R+F$ after translation, where $F$ is a real spherical
harmonic of degree three, and the converse holds for such supports.
Indeed, the trace term of a homogeneous cubic restricts to a linear
function on the sphere and accounts for a translation. The width is $2R$.
Choose a latitude
\begin{equation}\label{eq:latitude}
 n_s(\phi)=(\rho\cos\phi,\rho\sin\phi,s),\qquad
 \rho=\sqrt{1-s^2},\qquad 0<s<1 .
\end{equation}
Antipodal directions give the same view, so the circle at height $-s$
adds no new axes.

\begin{theorem}[Thirteen shadows]\label{thm:cubic}
For $\mathcal C$ and any height in \eqref{eq:latitude}, the following hold.
\begin{enumerate}
\item Given the width, any thirteen distinct views on the latitude
determine the body. Every choice of twelve on that latitude fails.
\item With unknown width, take any further direction $p$ with $|p_3|\ne s$.
Thirteen distinct views on the latitude together with $p$ determine the
body. Every choice of twelve on it together with $p$ fails.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\begin{scope}[shift={(0,0)}]
\draw[ink!45,line width=.6pt] (0,0) circle (1.30);
\draw[ink!55,dashed] (-1.3,0) arc[start angle=180,end angle=0,x radius=1.3,y radius=.32];
\draw[ink!50] (-1.3,0) arc[start angle=180,end angle=360,x radius=1.3,y radius=.32];
\draw[ink!40,densely dashed] (0,-1.38)--(0,1.5);
\draw[ocean,line width=.75pt] (0,.630) ellipse [x radius=1.126,y radius=.277];
\foreach \k in {0,...,12} {
  \fill[ocean] ({1.126*cos(360*\k/13+7)},{.630+.277*sin(360*\k/13+7)}) circle(1.55pt);
}
\fill[rust] (0,1.260) circle (2pt);
\draw[rust] (0,1.260)--(.63,1.51) node[right] {$p=e_3$};
\node[right,ink] at (1.17,.63) {$s=\tfrac12$};
\node[ink] at (0,-1.72) {Thirteen views and a pole};
\end{scope}
\begin{scope}[shift={(3.3,0)},x=.76cm,y=.92cm]
\foreach \a in {-1,1} {
 \draw[ink!20] (0,\a)--(12,\a);
 \node[left,ink] at (0,\a) {$\a$};
}
\draw[ink!60] (0,-1.14)--(0,1.16);
\draw[ink!65,->] (-.15,0)--(12.46,0) node[right] {$\phi$};
\draw[thick,ocean,samples=241,domain=0:12] plot(\x,{sin(180*\x)});
\foreach \k in {0,...,11} {\fill[rust] (\k,0) circle(1.8pt);}
\foreach \a/\lab in {0/0,6/\pi,12/2\pi} {\node[below] at (\a,-1.02) {$\lab$};}
\node[ink] at (6,1.52) {Scaled difference of two shadow areas};
\node[ink] at (6,-1.87) {Twelve equally spaced views can agree};
\end{scope}
\end{tikzpicture}
\caption{A cubic design with unknown width (left) and a collision for
twelve views (right). The curve is $\sin(6\phi)$ from \eqref{eq:sine}.
Theorem~\ref{thm:cubic} also covers unequally spaced views.}
\label{fig:design}
\end{figure}

With unknown width, two inequivalent members agreeing at thirteen points
on the circle necessarily have axial cubic terms. In this case a change in
width can compensate for a change in the harmonic. The reference view
removes the ambiguity.

For the general model let $S$ be a nonempty finite subset of
$\{3,5,7,\ldots\}$. Write $\mathcal H_j$ for the space of real homogeneous
harmonic polynomials of degree $j$ restricted to $S^2$, and put
\begin{equation}\label{eq:space}
 V=\bigoplus_{j\in S}\mathcal H_j,\qquad d=\sum_{j\in S}(2j+1),
 \qquad L=\max S .
\end{equation}
We admit all convex bodies with support functions
\begin{equation}\label{eq:model}
 h(u)=a\cdot u+R+F(u),\qquad F\in V,\quad R>0,\quad a\in\mathbb R^3 .
\end{equation}
Oddness gives constant width $h(u)+h(-u)=2R$. Equivalence means
equality of $R$ and equality of $F$ up to one global sign.

\begin{theorem}[Threshold for almost every configuration]\label{thm:generic}
For \eqref{eq:model}, put $N=2d-1$ if the width is given and $N=2d$
otherwise. For $m\ge N$ the determining tuples form an open set of full
product surface measure in $(S^2)^m$. For $1\le m<N$ a nonempty open
set of tuples fails to determine the model, even for smooth strictly
convex bodies arbitrarily close to the same ball.
\end{theorem}

For instance, $S=\{3,5\}$ gives $d=18$ and thresholds $35$ and $36$.
The lower statement rules out almost-everywhere sufficiency with fewer
views. Special configurations may require a separate analysis.
Corollary~\ref{cor:power} gives dimensions in which the thresholds
are absolute minima.

For a single degree, Theorem~\ref{thm:lat} characterizes exactly
which latitudes work through a finite list of Fourier coefficients.
The proof of necessity uses a nonzero degree on two possibly unequal
weight subspaces. Proposition~\ref{prop:exception} gives a failing
latitude and Corollary~\ref{cor:mixed} a second one in every odd degree $\ell\ge5$. In degree five we identify all
thirteen failing heights in $(0,1)$ in Proposition~\ref{prop:five}.

\subsection{Relation to previous work}

Gardner and Vol\v ci\v c~\cite{GV} study determination by full brightness
among convex bodies. Goodey, Schneider and Weil~\cite{GSW} give
examples with coinciding projection functions and a Baire category
theorem for combined width and brightness data. Gardner and
Milanfar~\cite{GM} study reconstruction from finite brightness samples
in the origin-symmetric setting. Our genericity concerns the directions,
with one tuple required to work for every body in the model.

Fang~\cite[Theorem~2 and Lemma~6.1]{Fang} uses circle means and third
Fourier magnitudes for polynomial odd parts. The polarization and
complex null cone in that work motivate our proof. In degree three
the area and width give the magnitude of the third Fourier coefficient,
as also follows from \cite[Proposition~6 and Lemma~7]{Onoda}.
Already in degree five, one area combines the squared magnitudes at
frequencies three and five with weights in the ratio $1:3$.

The problem belongs to generalized phase retrieval. Wang and
Xu~\cite{WX} treat quadratic measurements, including constrained
families. Once nondegeneracy is known, a finite witness argument
\cite{Amir} gives the generic upper bounds. For the reverse bounds we
construct real collisions that persist when the directions move.
The fixed-design stability estimate is related to \cite{Zhuang}.

In spin reconstruction Amiet and Weigert~\cite{AW} obtain a finite
candidate set from $4j+1$ coherent-state measurements for spin $j$.
For cubic harmonics the known-width upper bound also follows from the
two-circle polynomial theorem of Pohl, Li and Boche~\cite{PLB}
using the real harmonic symmetry, as detailed in Section~\ref{sec:cubic}.
The converse for every undersampled latitude, the unknown offset, and
the weighted higher-degree criterion require separate arguments.
\section{Polarization of shadow area}\label{sec:polar}

Choose an orthonormal basis $u,v$ of $n^\perp$ and write
$x(t)=u\cos t+v\sin t$. For $f(t)=F(x(t))$ and $g(t)=G(x(t))$ put
\begin{equation}\label{eq:polar}
 B_n(F,G)=\frac{1}{2\pi}\int_0^{2\pi}(f'g'-fg)\,dt .
\end{equation}
This symmetric bilinear form is independent of the basis. The support
function of the shadow is the restriction of $h_K$ to this circle.
For a smooth planar support function $h(t)$ the boundary parametrization
$hx+h'x'$ and integration by parts give the area
$\frac12\int_0^{2\pi}(h^2-(h')^2)\,dt$. If $h+h''$ vanishes somewhere,
apply the formula to $h+\varepsilon$ and pass to the limit.
The translation term has frequency one, whose weight in
\eqref{eq:polar} is zero. Oddness gives $f$ mean zero. Thus for two
bodies in \eqref{eq:model} with radii $R,R'$ and harmonic parts $F,G$,
\begin{equation}\label{eq:area}
 b_K(n)=R^2-B_n(F,F),\qquad
 b_K(n)-b_{K'}(n)=R^2-(R')^2-B_n(F-G,F+G).
\end{equation}
In particular $B_n(F,F)\ge0$, since the only frequencies present are
odd and the weight at frequency $k$ is $k^2-1$.

\begin{lemma}[Collision criterion]\label{lem:collision}
A nonempty tuple $(n_i)_{i=1}^m$ fails to determine the model if and only
if there are nonzero $X,Y\in V$ and a real number $c$ such that
\begin{equation}\label{eq:collision}
 B_{n_i}(X,Y)=c\qquad (1\le i\le m),
\end{equation}
where $c=0$ is required for known width.
\end{lemma}

\begin{proof}
If inequivalent bodies agree at all the views, then $F\ne\pm G$,
since otherwise any one view would give $R=R'$. Now use
\eqref{eq:area} with $X=F-G$ and $Y=F+G$.
Conversely, given \eqref{eq:collision}, put
\[
 F=\tfrac{t}{2}(X+Y),\qquad G=\tfrac{t}{2}(Y-X),\qquad
 R'=R_0,\qquad R=\sqrt{R_0^2+t^2c},
\]
where $R_0>0$ is the prescribed radius if given. For small $t>0$,
both candidate supports $h$ have $\nabla^2_{S^2}h+hI$ positive definite
by continuity from $R_0$. This gives convexity of their one-homogeneous
extensions and smooth strict convexity of the bodies. They have equal
data by \eqref{eq:area} and are inequivalent since $F-G=tX$ and $F+G=tY$
are nonzero.
\end{proof}

Write $Q(n)=n_1^2+n_2^2+n_3^2$. An even polynomial on the sphere of
degree at most $2k$ has a unique homogeneous representative of degree
$2k$. To obtain it, multiply each component of degree $2j$ by $Q^{k-j}$.
Uniqueness follows by radial scaling. We denote the homogenization of
$n\mapsto B_n(U,W)$ by $B(U,W)$, specifying its degree as needed.

\begin{lemma}[Highest degree of the area form]\label{lem:leading}
Let $U\in\mathcal H_a$ and $W\in\mathcal H_b$, with $a,b\ge3$ odd.
Set $2k=a+b$ and $\mu_k=4^{-k}\binom{2k}{k}$. Then $B_n(U,W)$ is
an even polynomial on the sphere of degree at most $2k$, and its
degree-$2k$ homogenization satisfies
\begin{equation}\label{eq:leading}
 B(U,W)\equiv (-1)^k\mu_k\frac{(a-1)(b-1)}{a+b-1}\,UW
 \pmod{Q}.
\end{equation}
Consequently $n\mapsto B_n(X,Y)$ is nonconstant for all nonzero
$X,Y\in V$.
\end{lemma}

\begin{proof}
We prove the formula for arbitrary homogeneous polynomials of degrees
$a,b$. Powers of linear forms span these spaces, so take
$U(x)=(A\cdot x)^a$ and $W(x)=(D\cdot x)^b$. Denote the circle mean of
their product by $M_{a,b}$. Comparing coefficients after substituting
$E=\lambda A+\nu D$ in
\[
 \operatorname{av}_t(E\cdot x(t))^{2k}
 =\mu_k\bigl(|E|^2-(E\cdot n)^2\bigr)^k
\]
shows that $M_{a,b}$ is even with degree-$2k$ term
$(-1)^k\mu_k U(n)W(n)$ and no terms of higher degree.
Since $x,x',n$ are orthonormal,
\[
 B_n(U,W)=ab\bigl(A\cdot D-(A\cdot n)(D\cdot n)\bigr)M_{a-1,b-1}
 -(ab+1)M_{a,b}.
\]
The ratio $\mu_{k-1}/\mu_k=2k/(2k-1)$ gives \eqref{eq:leading}.

The quadratic $Q$ is irreducible over $\mathbb C$ because it has rank
three. No nonzero harmonic form is divisible by $Q$. Indeed, in the
Fischer inner product, with monomials $x^\alpha$ orthogonal and squared
norms $\alpha!$, multiplication by $Q$ is adjoint to the Laplacian.
Apply \eqref{eq:leading} to the highest nonzero components of $X,Y$.
Their product survives modulo $Q$. All lower pairs vanish modulo $Q$
after homogenization to this same degree, as would a constant.
\end{proof}

\section{Proof of the almost-everywhere thresholds}\label{sec:generic}

\subsection{Sufficiency}

Normalize $X,Y$ in \eqref{eq:collision} to unit norm in a fixed Euclidean
structure on $V$, rescaling $c$ accordingly. The parameter space has
dimension $p=N-1$ in the notation of Theorem~\ref{thm:generic}, with
$2d-2$ parameters for the two unit vectors and one more when $c$ is free.
For each parameter choice, Lemma~\ref{lem:leading} makes
$n\mapsto B_n(X,Y)-c$ a nontrivial real analytic function on $S^2$.
Thus its zero set has dimension at most one. This is the setting of
the finite witness theorem of Amir et al.~\cite[Theorem~A.2]{Amir}.
We give the dimension argument here for completeness.

Consider the incidence set of parameters and $m$ directions satisfying
\eqref{eq:collision}. At each zero, in an analytic direction chart,
choose a nonzero partial derivative of least order in the two direction
variables. Such a derivative exists by analyticity and connectedness.
Removing one differentiation gives a function that vanishes at the
point and has a nonzero first derivative in the corresponding coordinate.
Do this separately for each view. The resulting $m$ equations have
independent differentials there, since the direction variables for
different views are disjoint. As the charts and derivatives vary, the
regular parts of these zero sets cover the incidence set by countably
many manifolds of dimension $p+2m-m=p+m$. For $m>p$ this is less than
$2m$, so their projections to $(S^2)^m$ have measure zero by Sard's
theorem.

The set of failing tuples is also closed. The two unit spheres are
compact and, when $c$ is free, the equation at the first view bounds
$|c|$ uniformly by continuity on the product of those spheres with $S^2$.
Hence the incidence set is compact and so is its projection. This
proves the upper bound and openness in Theorem~\ref{thm:generic}.

\subsection{A real obstruction on meridians}\label{sec:meridian}

To prove the lower bound, we construct a real solution of
\eqref{eq:collision} at which the $p$ equations can be varied
independently. In coordinates $(x,y,z)$ put
\[
 A=\operatorname{Re}\bigl[(x+\mathrm i y)^L\bigr],\qquad
 D=\operatorname{Im}\bigl[(x+\mathrm i y)^L\bigr],
 \qquad H(n)=B_n(A,D).
\]
Extend $B$ complex bilinearly. Rotating $n$ about the vertical axis by
$\phi$ multiplies $B_n(A+\mathrm i D,A+\mathrm i D)$ by $e^{2L\mathrm i\phi}$.
The only monomial of weight $2L$ and degree $2L$ in $n_1\pm\mathrm i n_2,n_3$
is $(n_1+\mathrm i n_2)^{2L}$.
Hence the degree-$2L$ homogenization is a multiple of this monomial,
and \eqref{eq:leading} makes the multiple real and nonzero.
Taking half the imaginary part shows that $H$ is a nonzero multiple
of $\operatorname{Im}\bigl[(n_1+\mathrm i n_2)^{2L}\bigr]$. Its zero set on the sphere
consists of the great circles in the $2L$ meridian planes of azimuths
$j\pi/(2L)$, $0\le j<2L$.

Consider the linear map from $V\times V$ to forms of degree $2L$,
\begin{equation}\label{eq:diff}
 (U,W)\longmapsto B(U,D)+B(A,W).
\end{equation}
We claim that its kernel is spanned by $(A,-D)$ and its image contains
no nonzero constant on the sphere. Suppose the output is constant there.
We restrict to the complex null cone $Q=0$ via
\begin{equation}\label{eq:cone}
 x+\mathrm i y=\xi^2,\qquad x-\mathrm i y=-\eta^2,\qquad z=\xi\eta .
\end{equation}
This parametrization covers the cone. Restriction takes the
complexification of $\mathcal H_j$ injectively to binary forms of degree
$2j$, since a polynomial vanishing on the cone is divisible by $Q$.
Indeed, modulo $Q$ we can reduce the exponent of $z$ to zero or one.
The remaining monomials in $x\pm\mathrm i y,z$ give distinct monomials
in $\xi,\eta$ up to signs.
The restrictions of $A,D$ are coprime, as their span contains both
$\xi^{2L}$ and $\eta^{2L}$.

Write $U_j,W_j$ for the components of degree $j$. At degree $2L$,
\eqref{eq:leading} gives $U_LD+AW_L=0$ on the cone. Coprimality and
equal degrees force $(U_L,W_L)=\lambda(A,-D)$, with $\lambda$ real
by injectivity and reality. Subtracting this kernel element leaves
the output unchanged. If a largest remaining degree $j<L$ exists,
homogenize the resulting constant equation to degree $L+j$.
The two leading multipliers in \eqref{eq:leading} agree, so
$U_jD+AW_j=0$ on the cone. This forces $A$ to divide $U_j$ and $D$
to divide $W_j$ as binary forms. Both must vanish since $2j<2L$,
a contradiction. This proves the claim.

The image in \eqref{eq:diff} has dimension $2d-1$ and contains $H$.
When $c$ is free, adjoining the constant direction $Q^L$ increases
the dimension to $2d$. Restriction of either space to the zero set
of $H$ on $S^2$ loses exactly one dimension. Indeed, any homogeneous
form vanishing on these circles vanishes on their planes by scaling.
It is divisible by the product of the $2L$ distinct linear equations
of the planes and hence is proportional to $H$.

The restricted space therefore has dimension $p$. Choose $p$ points
on the circles whose evaluations form a basis of its dual. Such a
choice exists because only the zero function is annihilated by all
evaluations. At $(X,Y,c)=(A,D,0)$ the derivative of the $p$ residuals
$B_{n_i}(X,Y)-c$ in the unrestricted parameters $X,Y$ and, when free,
$c$ has full row rank by \eqref{eq:diff}. Choose an invertible
$p\times p$ submatrix and hold the two remaining parameter coordinates
fixed at their initial values. The implicit function theorem solves
for the selected coordinates under every sufficiently small perturbation
of the directions. The two factors remain nonzero, so
Lemma~\ref{lem:collision} supplies inequivalent bodies arbitrarily close
to the same ball. Forgetting views preserves failure and projects open
sets to open sets. This completes the proof of Theorem~\ref{thm:generic}.

\subsection{Dimensions with an absolute minimum}

\begin{corollary}\label{cor:power}
If $d=2^k+1$ for an integer $k\ge1$, the minimum number of views
over all determining configurations is $2d-1$ for known width and
$2d$ for unknown width. In particular, for $S=\{3,5,7\}$ the two
minima are $65$ and $66$.
\end{corollary}

\begin{proof}
Wang and Xu~\cite[Theorem~5.1(ii)]{WX} show that in these dimensions
at least $2d-1$ real quadratic forms are needed to determine every
vector in $\mathbb R^d$ up to sign. For known width a determining tuple
must have this property on $V$ for the forms $F\mapsto B_{n_i}(F,F)$.
Indeed, any two vectors $F\ne\pm G$ with equal values give a collision
by Lemma~\ref{lem:collision} with $X=F-G$ and $Y=F+G$. For unknown
width the same reasoning applies to the $m-1$ quadratic forms
\[
 F\longmapsto B_{n_i}(F,F)-B_{n_1}(F,F),\qquad 2\le i\le m,
\]
since equal differences give \eqref{eq:collision} with
$c=B_{n_1}(X,Y)$. Thus $m-1\ge2d-1$ in this case.
Theorem~\ref{thm:generic} supplies determining tuples at both bounds.
For the stated example $d=7+11+15=33$.
\end{proof}
\section{Optimal sampling on a latitude}\label{sec:latitude}

Fix one odd degree $\ell\ge 3$ and take $V=\mathcal H_\ell$.
We characterize the heights $0<s<1$ at which the latitude
\eqref{eq:latitude} determines the model. The test involves finitely many
coefficients. A zero of even one of them forces a collision on the entire
circle.

Let $R_\phi$ denote rotation about the vertical axis through angle $\phi$.
Choose a basis $E_j$, $-\ell\le j\le\ell$, of the complexified harmonic
space such that
\[
 E_j(R_\phi u)=e^{\mathrm i j\phi}E_j(u),\qquad
 E_{-j}=\overline{E_j}.
\]
Indeed, restriction via \eqref{eq:cone} identifies this space with the
binary forms of degree $2\ell$ by injectivity and dimension. Rotation
acts on $(\xi,\eta)$ by $(e^{\mathrm i\phi/2}\xi,e^{-\mathrm i\phi/2}\eta)$,
so each weight occurs once. Write $Z=E_0$ for the real axial harmonic.
For real $X=\sum_j x_jE_j$ we have $x_{-j}=\overline{x_j}$. Let $V_a$
be the real subspace supported on $|j|\le a$, of dimension $2a+1$.

Write $\mathcal T_m$ for the real trigonometric polynomials of degree
at most $m$. Extend $B_n$ complex bilinearly. Rotation of the circle
in \eqref{eq:polar} gives
\begin{equation}\label{eq:beta}
 \mathcal B_s(X,Y)(\phi):=B_{n_s(\phi)}(X,Y)
   =\sum_{i,j}\beta_{ij}(s)x_i y_j e^{\mathrm i(i+j)\phi},
 \qquad \beta_{ij}(s):=B_{n_s(0)}(E_i,E_j).
\end{equation}
Call $s$ \emph{regular} if $\beta_{ij}(s)\ne0$ for all
$0\le i,j\le\ell$. Otherwise call the height \emph{exceptional}.
This condition is independent of the chosen weight basis.
For unknown width, subtract the measurement at a reference direction
$p\in S^2$ and put
\[
 \mathcal B_{s,p}(X,Y)=\mathcal B_s(X,Y)-B_p(X,Y),
\]
where the last term is a constant function of $\phi$.

\begin{theorem}[Latitude criterion]\label{thm:lat}
All but finitely many heights in $(0,1)$ are regular.
For known width the whole latitude determines the model if and only if
$s$ is regular. For unknown width the whole latitude together with $p$
determines the model if and only if $s$ is regular and
\begin{equation}\label{eq:ref}
 B_p(Z,Z)\ne\beta_{00}(s).
\end{equation}
The pole $e_3$ always satisfies \eqref{eq:ref}.

Whenever the full design determines the model, any $4\ell+1$ distinct
azimuths suffice, retaining $p$ in the unknown-width case. At every
height, any $4\ell$ azimuths fail for known width. For unknown width
these azimuths fail even with any one additional view.

At a regular height, if the width is unknown and no reference is given,
the only ambiguities on the whole latitude occur among axial harmonics.
Every axial member, including a ball, has an inequivalent partner.
\end{theorem}

\subsection{The highest frequency}

For $i,j\ge0$, the degree-$2\ell$ homogeneous representative of
$B(E_i,E_j)$ is nonzero by Lemma~\ref{lem:leading} and has weight $i+j$.
In each monomial the exponents of $n_1+\mathrm i n_2$ and
$n_1-\mathrm i n_2$ have difference $i+j$. Thus $\beta_{ij}(s)$ is
$(1-s^2)^{(i+j)/2}$ times a polynomial in $s$. If that polynomial
vanished identically, the homogeneous form would vanish on an open
hemisphere and hence everywhere. This proves finiteness of the exceptional
set.

On $S^2$ axial symmetry makes $Z$ a polynomial in the vertical
coordinate. Its degree is exactly $\ell$ by orthogonality to lower
degrees. Its restriction to the equator vanishes by oddness. In every
nonpolar view the vertical coordinate on the viewing circle is a nonzero
sinusoid, so the restriction retains frequency $\ell$. Formula
\eqref{eq:polar} then gives
$B_{e_3}(Z,Z)=0$ and $\beta_{00}(s)>0$ for $0<s<1$.

Use $\mathcal A=\mathcal B_s$ for known width and
$\mathcal A=\mathcal B_{s,p}$ for unknown width with a reference.
By Lemma~\ref{lem:collision}, failure on either design is equivalent
to $\mathcal A(X,Y)$ vanishing at all the chosen azimuths for some
nonzero real $X,Y$. For the full latitude the same criterion follows
directly from the proof of that lemma.

If $i,j$ are the largest occupied weights of $X,Y$, they are
nonnegative. For $i+j>0$ the only contribution at frequency $i+j$
is $\beta_{ij}(s)x_i y_j$, unchanged by reference subtraction.
For $i=j=0$ the output is constant, with coefficient
$\alpha x_0y_0$, where
\[
 \alpha=\beta_{00}(s)\quad\text{or}\quad
 \alpha=\beta_{00}(s)-B_p(Z,Z),
\]
respectively. Thus the stated conditions suffice. If \eqref{eq:ref}
fails, two axial factors give a collision. Since the output lies in
$\mathcal T_{2\ell}$, its values at $4\ell+1$ distinct azimuths determine
it by trigonometric interpolation.

Without a reference, equality of data for unknown width requires
$\mathcal B_s(F-G,F+G)$ to be constant. At a regular height, for an
inequivalent pair both factors must therefore be axial, as must $F,G$.
Conversely, a support $R+aZ$ with $a\ne0$ has constant normalized
brightness $R^2-a^2\beta_{00}(s)>0$ on the latitude. A ball with this
squared radius has the same data. Starting from a ball of radius $R$,
take a small nonzero $a$ and increase the squared radius by
$a^2\beta_{00}(s)$ to obtain an axial partner.

\subsection{Degree on two weight subspaces}

The converse requires the degree calculation for two possibly different
weight ranges. Write $S(U)$ for the unit sphere in a real coefficient
space $U$ with a Euclidean norm.

\begin{lemma}\label{lem:degree}
Let $1\le a,b\le\ell$. Suppose $\alpha\ne0$ and
$\beta_{ij}(s)\ne0$ whenever $0\le i\le a$, $0\le j\le b$ and $i+j>0$.
Then the map
\[
 S(V_a)\times S(V_b)\longrightarrow S(\mathcal T_{a+b}),\qquad
 (X,Y)\longmapsto \frac{\mathcal A(X,Y)}{\|\mathcal A(X,Y)\|}
\]
is well defined and has absolute degree $2\binom{a+b}{a}$.
In particular it is onto.
\end{lemma}

\begin{proof}
Use the real constant coordinate and the complex coordinates of positive
index in each space. In the output, deform the constant term linearly to
$\alpha x_0y_0$. At each positive frequency $k$ remove linearly all
terms with a negative input index. The highest occupied coefficient
identified above persists throughout, including for two axial factors.
If $\alpha<0$, reflect the real output coordinate, which preserves
absolute degree. Move the resulting constant multiplier to $1$ through
positive reals and each remaining multiplier at positive frequency to
$1$ through $\mathbb C\setminus\{0\}$. The same highest coefficient
stays nonzero. Normalizing throughout reduces the calculation to
multiplication of complex polynomials of degrees at most $a,b$ with
real constant terms, followed by normalization.

Take a unit target of degree $a+b$ with positive constant term and
distinct nonzero roots. On each positive-constant hemisphere divide by
the constant term. In these charts the map is ordinary multiplication
of polynomials with constant term one. Each choice of $a$ roots for
the first factor gives exactly one preimage. At such a factorization
$P Q_1$, the derivative
\[
 (U,W)\longmapsto UQ_1+PW
\]
is complex linear and invertible. Indeed, coprimality forces a kernel
vector to have $P\mid U$ and $Q_1\mid W$, and the degree bounds and
zero constant terms force $U=W=0$. The $\binom{a+b}{a}$ local signs
therefore agree. The other preimages are obtained by negating both
factors. The antipodal maps on $S^{2a}$ and $S^{2b}$ each reverse
orientation, so their product preserves it. The signs add as claimed.
\end{proof}

The same absolute degree occurs for multiplication of real polynomials
of degrees at most $2a,2b$ \cite[p.~38]{Lam}, \cite[Proposition~9.5]{Ziv}. Indeed, at the
end of the homotopy, restore all omitted Fourier products with multiplier
one by linear interpolation, including the conjugate pairs at frequency
zero. The highest coefficient again survives. The resulting map
multiplies real trigonometric polynomials. The linear isomorphisms
$f\mapsto(1+t^2)^m f(2\arctan t)$ from $\mathcal T_m$ to real
polynomials of degree at most $2m$ intertwine the two multiplications.

\subsection{Necessity and the sample count}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:lat}]
Assume $\alpha\ne0$. If the height is exceptional, choose a vanishing
$\beta_{ij}(s)$ with $i\ge j\ge0$ and $i+j$ minimal. We have $i>0$.
Put $U=e^{\mathrm i t}E_i$. When $j=0$, use $X=\Re U$, $Y=Z$.
When $i=j$, use $X=\Re U$, $Y=\Im U$. In these cases the latitude
pairing is respectively the real part of $\mathcal B_s(U,Z)$ or half
the imaginary part of $\mathcal B_s(U,U)$, hence zero. Choose $t$ to
annul the reference pairing as well, since it is a sinusoid in $t$ or
$2t$, possibly identically zero.

It remains to treat $i>j\ge1$. The two extreme frequencies
$\pm(i+j)$ vanish on $V_i\times V_j$, so $\mathcal A$ takes this
product into $\mathcal T_{i+j-1}$. If the full design determined the
model, normalization would give a map
\[
 S(V_i)\times S(V_j)\longrightarrow S(\mathcal T_{i+j-1}).
\]
On $S(V_{i-1})\times S(V_j)$ its absolute degree is
$2\binom{i+j-1}{j}$ by minimality and Lemma~\ref{lem:degree}.
But $S(V_{i-1})$ bounds a hemisphere $D^{2i-1}$ in $S(V_i)$,
obtained by adjoining one real coordinate of weight $i$.
The restriction thus extends over $D^{2i-1}\times S(V_j)$.
Its degree must be zero, since the boundary fundamental class maps
to zero in the homology of this filling. This contradiction proves
necessity.

Finally, whenever the full design succeeds, Lemma~\ref{lem:degree}
with $a=b=\ell$ gives every direction in $\mathcal T_{2\ell}$ as an
output. At any $4\ell$ azimuths some nonzero polynomial in that
space vanishes, since its dimension is $4\ell+1$. Taking an output
proportional to this polynomial gives a collision. When the full
design fails, the same collision already works on every subset.
\end{proof}

\begin{corollary}[Perturbations of a failing design]\label{cor:perturb}
At a regular height, every tuple of $4\ell$ distinct latitude views
continues to fail for known width under all sufficiently small
perturbations on $S^2$. The same holds for unknown width with a
reference satisfying \eqref{eq:ref}, even when the reference also moves.
\end{corollary}

\begin{proof}
Append one more distinct azimuth. Evaluation at the resulting $4\ell+1$
points is an isomorphism on $\mathcal T_{2\ell}$. Composing with
$\mathcal A$ and normalizing thus gives a map of nonzero degree by
Lemma~\ref{lem:degree}. The unnormalized vector is uniformly separated
from zero on the compact product of unit spheres. For small perturbations
of the views, straight-line interpolation of the original and perturbed
vectors avoids zero, so normalization preserves the degree. The perturbed
map hits the last coordinate vector. Its first $4\ell$ entries vanish,
giving the required collision by Lemma~\ref{lem:collision}.
\end{proof}

\subsection{An exceptional height in every odd degree above three}

\begin{proposition}\label{prop:exception}
For every odd $\ell\ge5$, the entire latitude at
$s=\sqrt{3/(2\ell-3)}$ together with any one additional direction
fails to determine the model even for known width.
\end{proposition}

\begin{proof}
The harmonic $W=z(x+\mathrm i y)^{\ell-1}$ has weight $\ell-1$.
By weight and degree, the homogeneous representative of $B(W,W)$
is $(n_1+\mathrm i n_2)^{2\ell-2}$ times a linear combination of
$Q(n)$ and $n_3^2$. Reducing modulo $Q$ in \eqref{eq:leading} gives
\[
 B_n(W,W)=(n_1+\mathrm i n_2)^{2\ell-2}\bigl(bQ(n)-a n_3^2\bigr),
 \qquad a=\mu_\ell\frac{(\ell-1)^2}{2\ell-1}.
\]
At $n=e_1$, restrict $W$ to $(0,\sin t,\cos t)$. Up to a real sign
the result is $f(t)=\sin^{\ell-1}t\cos t$, with derivative
$(\ell-1)\sin^{\ell-2}t-\ell\sin^\ell t$. Using
$\operatorname{av}\sin^{2k}t=\mu_k$ in \eqref{eq:polar} gives
\[
 b=(\ell-1)^2\mu_{\ell-2}
  -[2\ell(\ell-1)+1]\mu_{\ell-1}
  +(\ell^2+1)\mu_\ell=\frac{3a}{2\ell-3}.
\]
Hence $B_n(W,W)$ vanishes on the asserted latitude. Given the extra
direction $p$, choose $U=e^{\mathrm i t}W$ with $\Re B_p(U,U)=0$.
At every specified view we then have
$B_n(\Re U,\Re U)-B_n(\Im U,\Im U)=\Re B_n(U,U)=0$.
Thus $1+\delta\Re U$ and $1+\delta\Im U$ are inequivalent supports
with equal data for all sufficiently small $\delta>0$.
\end{proof}

The pair in Proposition~\ref{prop:exception} may depend on $p$. For example,
when $\ell=5$ and $W=z(x+\mathrm i y)^4$, the quadratic expression is
\[
 B_n(W,W)=\tfrac1{16}(n_1+\mathrm i n_2)^8(3-7n_3^2),\qquad n\in S^2.
\]
At the height $\sqrt{3/7}$, the real and imaginary parts already
give equal areas with the pole as reference.

\begin{corollary}[A second exceptional height]\label{cor:mixed}
For each odd $\ell\ge5$ the height given by
\[
 s^2=\frac{8\ell-9}{(2\ell-3)(2\ell-1)}
\]
is also exceptional. At this height the full latitude fails for known
width, and the full latitude with any one reference fails for unknown width.
\end{corollary}

\begin{proof}
Write $w=x+\mathrm i y$ and set
$U=(z^2-Q/(2\ell-1))w^{\ell-2}$, a harmonic of weight $\ell-2$.
With $W$ and $a$ as in Proposition~\ref{prop:exception}, the rotation
generator $D=z\partial_x-x\partial_z$ satisfies
$2DW=(2\ell-1)U-w^\ell$. Differentiating rotation covariance gives
\[
 D B(W,W)=(2\ell-1)B(U,W)-B(w^\ell,W),
\]
where we use the same variables $(x,y,z)$ for the viewing vector in
the homogeneous output. By weight and \eqref{eq:leading},
$B(w^\ell,W)=-azw^{2\ell-1}$. Differentiating the formula for $B(W,W)$
and using $2xw=w^2+Q-z^2$ therefore gives
\[
 B(U,W)=azw^{2\ell-3}
 \left(\frac{8\ell-9}{(2\ell-3)(2\ell-1)}Q-z^2\right).
\]
Thus $\beta_{\ell-2,\ell-1}(s)=0$. The stated squared height lies
strictly between $3/(2\ell-3)$ and $1$ for $\ell\ge5$.
Apply Theorem~\ref{thm:lat}.
\end{proof}

\subsection{The complete list in degree five}\label{sec:five}

\begin{proposition}\label{prop:five}
In degree five exactly thirteen heights $s\in(0,1)$ are exceptional.
Their squares are the distinct roots in $(0,1)$ of the entries
in Table~\ref{tab:five}. At every other height, any $21$ distinct
views on that latitude determine the known-width model, and every $20$ fail.
The same counts apply with an additional pole view for unknown width.
\end{proposition}

\begin{proof}
Put $q=s^2$ and $P_5(z)=(63z^5-70z^3+15z)/8$. For $0\le j\le5$ use
the standard spherical harmonic
$E_j=(x+\mathrm i y)^j P_5^{(j)}(z)$ on the unit sphere, with the
superscript denoting ordinary differentiation. In the viewing plane
at $\phi=0$ use $x=s\cos t,\ y=\sin t,\ z=-\rho\cos t$. Write
\[
 f_{j,k}=[v^k]\!
 \left(\frac{(s+1)v+(s-1)v^{-1}}{2}\right)^j
 P_5^{(j)}\!\left(-\frac{\rho}{2}(v+v^{-1})\right),
 \qquad v=e^{\mathrm i t}.
\]
Only modes $\pm3,\pm5$ contribute to the area form. Thus the table
is obtained by expanding
\begin{equation}\label{eq:five}
 \beta_{ij}
 =8(f_{i,3}f_{j,-3}+f_{i,-3}f_{j,3})
 +24(f_{i,5}f_{j,-5}+f_{i,-5}f_{j,5})
\end{equation}
and substituting $\rho^2=1-q$. For example,
$\beta_{43}=-(99225/32)s\rho^7(63q-31)$.

\begin{table}[ht]
\centering
\caption{Degree-five multipliers. We omit nonzero constant factors and
powers of $s$ and $\rho$. The last column lists the integers $k$ for
which an interior root lies in $(k/100,(k+1)/100)$ in the variable $q=s^2$.
Repeated entries denote the same root.}\label{tab:five}
\small
\begin{tabular}{cll}
\toprule
$(i,j)$ & Remaining factor in $q$ & $k$\\
\midrule
$(0,0)$ & $567q^2-234q+67$ & ---\\
$(1,0)$ & $189q^2-138q+29$ & ---\\
$(1,1)$ & $63q^2-30q+7$ & ---\\
$(2,0)$ & $189q^3-129q^2+q+19$ & ---\\
$(2,1)$ & $(3q-1)(21q-11)$ & $33,52$\\
$(2,2)$ & $(3q-1)^2$ & $33$\\
$(3,0)$ & $567q^3-153q^2-455q+201$ & $53,68$\\
$(3,1)$ & $189q^3-165q^2-q+17$ & $46,69$\\
$(3,2)$ & $(3q-1)(9q-7)$ & $33,77$\\
$(3,3)$ & $567q^2-558q+103$ & $24,73$\\
$(4,0)$ & $63q^3+95q^2-75q-3$ & $60$\\
$(4,1)$ & $(q+1)(21q-11)$ & $52$\\
$(4,2)$ & $21q^2-4q-3$ & $48$\\
$(4,3)$ & $63q-31$ & $49$\\
$(4,4)$ & $7q-3$ & $42$\\
$(5,0)$ & $63q^2+230q+15$ & ---\\
$(5,1)$ & $21q^2+46q+1$ & ---\\
$(5,2)$ & $21q+23$ & ---\\
$(5,3)$ & $63q+23$ & ---\\
$(5,4), (5,5)$ & $1$ & ---\\
\bottomrule
\end{tabular}
\end{table}

For the first three entries the discriminants are negative. For
$(2,0)$ put $q=x/(1+x)$ and multiply by $(1+x)^3$. This gives
$19+x(80x^2-70x+58)>0$ for $x>0$. The entries with $i=5$ are
positive. For each remaining nonlinear factor, substitution
at the endpoints of each indicated interval gives opposite signs.
The number of such intervals attains the upper bound on positive roots
from Descartes' rule of signs for that factor. The linear factors give
their listed roots directly. The only repetitions come from $3q-1$
and $21q-11$. This gives thirteen distinct roots and the result
follows from Theorem~\ref{thm:lat}.
\end{proof}

For comparison, the fixed-angle spin tomography discussed by
Filippov and Man'ko~\cite[after (39)]{FM} uses a distribution at each
direction. Its rank test excludes zeros of associated Legendre functions.
The height in Proposition~\ref{prop:exception} is itself a classical
nodal height. Differentiating the Legendre polynomial of degree $\ell-1$
exactly $\ell-4$ times gives a nonzero multiple of
$s((2\ell-3)s^2-3)$. The weighted products in \eqref{eq:beta} can
also vanish where all the corresponding linear tests pass.

For example, at $s^2=31/63$ the off-diagonal entry $\beta_{43}$ vanishes,
yet no associated Legendre function of integer degree $L\le10$
and order $0\le m\le L$ vanishes there. Indeed, after removal of the
factor $s$ in the odd case, $2^L P_L^{(m)}(s)$ is a polynomial in
$q=s^2$ with integer coefficients. Its constant term comes from the
index $k=\lfloor(L-m)/2\rfloor$ in the Legendre expansion and equals
\[
 (-1)^k\frac{(2L-2k)!}{k!(L-k)!(L-2k-m)!}.
\]
It is prime to $31$ since $2L\le20$. The rational root theorem excludes
$31/63$, and the extra factor $(1-s^2)^{m/2}$ is nonzero.
This distinguishes the two tests already in degree five.

\section{Cubic harmonics}\label{sec:cubic}

\subsection{Proof of Theorem~\ref{thm:cubic}}

At $n=n_s(\phi)$ take the orthonormal frame of $n^\perp$ given by
\[
 u=(s\cos\phi,s\sin\phi,-\rho),\qquad
 v=(-\sin\phi,\cos\phi,0),\qquad Z_\phi=u+\mathrm i v .
\]
The restriction of $F\in\mathcal H_3$ has frequencies $\pm1,\pm3$.
Since $u\cos t+v\sin t=(e^{-\mathrm i t}Z_\phi+
e^{\mathrm i t}\overline{Z_\phi})/2$, the coefficient at $-3$ is
$F(Z_\phi)/8$. By \eqref{eq:polar},
\begin{equation}\label{eq:cub}
 B_n(F,F)=\tfrac14|F(Z_\phi)|^2 .
\end{equation}
Set $r=\sqrt{(1-s)/(1+s)}$.
The coordinates $(x+\mathrm i y,x-\mathrm i y,z)$ of $Z_\phi$ are
$\rho(-re^{\mathrm i\phi},r^{-1}e^{-\mathrm i\phi},-1)$. Hence
\begin{equation}\label{eq:coeff}
 F(Z_\phi)=\rho^3\sum_{j=-3}^3 c_j r^j e^{\mathrm i j\phi},\qquad
 c_{-j}=(-1)^j\overline{c_j}.
\end{equation}
The coefficients are independent of height. The reality relation follows
by conjugation and interchange of $x+\mathrm i y$ and $x-\mathrm i y$.
These seven real coordinates determine $F$. Indeed, varying
$re^{\mathrm i\phi}$ covers an open subset of the projective null conic,
and restriction to the cone is injective as in Section~\ref{sec:meridian}.
Each coordinate thus rescales the corresponding weight coordinate, with
the signed conjugacy convention in \eqref{eq:coeff}.

For two real inputs write $x_i,y_j$ for their coordinates in
\eqref{eq:coeff}. Polarization gives
\begin{equation}\label{eq:polar3}
 \widehat{\mathcal B_s(X,Y)}_k=\frac{\rho^6}{8}
 \sum_{i+j=k}
 \left((-1)^j r^{i-j}+(-1)^i r^{j-i}\right)x_i y_j .
\end{equation}
When $i=j$ the summands in parentheses coincide. Otherwise their
absolute values differ because $0<r<1$. All heights are therefore
regular. For a nonzero axial cubic \eqref{eq:cub} is proportional to
$(1-s^2)^3$, strictly decreasing for $0\le s\le1$.
Thus \eqref{eq:ref} is precisely $|p_3|\ne s$.
Theorem~\ref{thm:lat} proves Theorem~\ref{thm:cubic}. In this case
the degree in Lemma~\ref{lem:degree} has absolute value $2\binom63=40$.
The axial ambiguity statement follows because thirteen samples determine
the trigonometric polynomial of degree at most six.

For Figure~\ref{fig:design}, let $h_\pm=1+\delta(A\pm D)$ with
$L=3$ in Section~\ref{sec:meridian} and $\delta>0$ small. By
\eqref{eq:cub} the two normalized brightnesses satisfy
\begin{equation}\label{eq:sine}
 b_+(n_s(\phi))-b_-(n_s(\phi))=
 \tfrac12\delta^2(1-s^2)^3\sin(6\phi).
\end{equation}
These bodies are related by rotation and are inequivalent with fixed axes.

\subsection{A two-circle proof of the known-width upper bound}

The real harmonic symmetry in \eqref{eq:coeff} is closely related to
the Majorana representation \cite[(3.5)--(3.6)]{Dennis}. Put
$P(z)=\sum_{j=-3}^3 c_j z^{j+3}$. Its degree is at most six and
\[
 P(-1/\overline z)=-\overline z^{-6}\overline{P(z)}\qquad(z\ne0).
\]
By \eqref{eq:area} and \eqref{eq:cub}, thirteen measured areas with
known width give thirteen moduli of $P$ on $|z|=r$. The identity
supplies thirteen more on $|z|=1/r$. Apply \cite[Theorem~7]{PLB}
to $w\mapsto P(w/r)$, using the thirteen outer samples on $|w|=1$
and any eleven inner samples on $|w|=r^2$. This recovers the polynomial
up to a constant of unit modulus. For a nonzero polynomial the symmetry
forces this constant to be real, leaving just the two signs. The zero
polynomial is identified directly. This explains the known-width
sufficiency count independently of the lower bound.

\section{Inversion and stability}

\subsection{A descending reconstruction}

For a regular latitude in Theorem~\ref{thm:lat}, interpolate
$b(\phi)=b_K(n_s(\phi))=\sum_k\widehat b_k e^{\mathrm i k\phi}$
from $4\ell+1$ values. Let $F=\sum_j x_j E_j$ in the basis of
\eqref{eq:beta}. If $b$ is nonconstant its highest frequency is $2m$,
where $m>0$ is the largest occupied weight of $F$. Successive positive
frequencies yield
\begin{equation}\label{eq:inverse}
\begin{aligned}
 x_m^2&=-\widehat b_{2m}/\beta_{mm},\\
 x_j&=\frac{-\widehat b_{m+j}-
 \displaystyle\sum_{i=j+1}^{m-1}\beta_{i,m+j-i}\,x_i x_{m+j-i}}
 {2\beta_{mj}x_m},\qquad j=m-1,\ldots,0 .
\end{aligned}
\end{equation}
Indeed, at frequency $m+j$ no index less than $j$ can occur.
Choose either square root for $x_m$. The other choice negates all
coefficients. Reality supplies the negative indices. The mean gives
$R^2=\widehat b_0+\sum_i\beta_{i,-i}x_i x_{-i}$ when needed.
For constant $b$ only $x_0$ can occur. If $R$ is known, solve
$b=R^2-\beta_{00}x_0^2$. Otherwise the equation
$b_K(p)=R^2-B_p(Z,Z)x_0^2$ and \eqref{eq:ref} determine both unknowns.

For cubics one may use the coordinates of \eqref{eq:coeff} with
multipliers from \eqref{eq:polar3}. At the pole, letting $s\to1$ gives
$R^2=b_K(e_3)+16|c_3|^2$. As a concrete example, take the minimum-volume
member of $\mathcal C$ at width two in \cite[Theorem~2]{Onoda}.
Its centered support in suitable coordinates is $1+\lambda x_1x_2x_3$.
Since $|(Z_\phi)_j|^2=1-n_j^2$, formula \eqref{eq:cub} gives
\[
 b_K(n)=1-\frac{\lambda^2}{4}\prod_{j=1}^3(1-n_j^2),
 \qquad \lambda=\frac{3\sqrt6}{8}.
\]
The largest positive index is two in these axes and three after a
generic rotation. Formula \eqref{eq:inverse} is an exact-data inverse.
A small leading coefficient can cause a large numerical error in the
divisions, even when a fixed configuration determines the model.

\subsection{Stability for a fixed configuration}

Fix a Euclidean norm on $V$. For supports $R+F$ and $R'+G$, put
\[
 E=\max_i |b_K(n_i)-b_{K'}(n_i)|,\qquad
 d_\pm(F,G)=\min\{\|F-G\|,\|F+G\|\}.
\]
The product estimate below is the real quadratic stability bound
of \cite[Theorem~2.3]{Zhuang} applied to the measurements or to their
differences. We include the argument to account for the width.

\begin{proposition}\label{prop:stability}
In the known-width case assume $R=R'$. For a fixed determining tuple
there is a constant $C$, depending only
on the model, the tuple and the norms, such that
\begin{equation}\label{eq:stability}
 |R^2-(R')^2|+\|F-G\|\,\|F+G\|\le CE .
\end{equation}
The Hausdorff distance modulo translation and point reflection is at
most $C'\sqrt E$. The exponent $1/2$ is optimal near balls. The estimate
is Lipschitz if $R+R'$ and $\|F\|+\|G\|$ are bounded below by fixed
positive numbers.
\end{proposition}
\begin{proof}
For known width, $\max_i|B_{n_i}(X,Y)|$ has a positive minimum on
unit pairs by compactness and Lemma~\ref{lem:collision}. For unknown
width use $B_{n_i}-B_{n_1}$ instead. At $(F-G,F+G)$ the differences
are bounded by $2E$, giving the product bound. One equation in
\eqref{eq:area} and boundedness of $B_{n_1}$ then control the offset.

The product dominates $d_\pm^2$ and
$\tfrac12(\|F\|+\|G\|)d_\pm$. Also $|R-R'|^2\le|R^2-(R')^2|$.
Norm equivalence and the support-function formula for Hausdorff
distance give the estimates. For fixed $F\ne0$ compare the ball
of radius $R$ with the support $R+tF$ as $t\to0$. The data error
has order $t^2$, while the distance has order $|t|$ even after
translation, since the subspace of linear functions is closed
and does not contain $F$.
\end{proof}

\subsection{Approach to the equator}

In degree three fix thirteen distinct azimuths $\phi_i$.
Let $\gamma(s)$ be the minimum of
$\max_i|\mathcal A(X,Y)(\phi_i)|$ over unit pairs, using
$\mathcal A=\mathcal B_s$ for known width and
$\mathcal A=\mathcal B_{s,e_3}$ otherwise.

\begin{proposition}\label{prop:equator}
In both cases $cs\le\gamma(s)\le Cs$ for all sufficiently small
$s>0$ and some $c,C>0$ independent of $s$.
\end{proposition}
\begin{proof}
Divide each odd Fourier coefficient in the output by $s$ and keep
every even coefficient unchanged. By \eqref{eq:polar3} the transformed
multipliers extend continuously to $s=0$. For even $i+j$ the signs
agree. For odd $i+j$ the difference $i-j$ is nonzero, so
$\log r=-s+O(s^3)$ gives a simple zero before division.
The limiting highest coefficients are therefore nonzero. The constant
coefficient on two axial inputs also stays nonzero with the pole
subtraction. By the highest-frequency argument and compactness, the
transformed output has coefficient norm bounded below uniformly on
unit pairs for small $s$. Undoing the division costs at most a factor
$1/s$. Evaluation at the fixed azimuths is an isomorphism on
$\mathcal T_6$ independent of $s$. For the upper bound choose a unit
axial factor and a unit factor supported in weights $\pm1$. Only
frequencies $\pm1$ occur, both of size $O(s)$, and the pole pairing
vanishes.
\end{proof}

\section{Limits of the model}

Even all shadow areas can fail to determine a smooth body of constant
width. Take nonzero smooth odd functions $f,g$ supported in disjoint
pairs of small antipodal caps, leaving an open set unused. For small
$t>0$ the functions
\[
 1+t(f+g),\qquad 1+t(f-g)
\]
are supports of smooth strictly convex bodies of width two. On each
great circle the cross term in \eqref{eq:polar} vanishes pointwise.
The bodies are inequivalent since neither $f$ nor $g$ can be linear.
This is a localized version of the ambiguity discussed in \cite{GSW}.

Two questions remain for the known-width cubic model. Does some
configuration of twelve directions in space determine every member?
For the rotation-invariant $L^2$ norm, which thirteen-direction tuple
maximizes $\min_{\|X\|_2=\|Y\|_2=1}\max_i |B_{n_i}(X,Y)|$?
The open-set obstruction and the equatorial estimate leave both
questions open.

\paragraph{Research contribution and use of generative AI.}
Yuji Onoda conceived the project as an extension of his earlier work
on symmetric shadows and directed the investigation. OpenAI's ChatGPT (Codex, GPT-6)
was used on 17 December 2026 to develop the specific recovery problem,
formulate theorems, construct and check proofs, search the literature,
write verification code and generate the manuscript, including the
\LaTeX{} for Figure~\ref{fig:design} and Table~\ref{tab:five}.
The text is primarily AI-generated. The figure and table are derived
from \eqref{eq:latitude}, \eqref{eq:sine} and \eqref{eq:five}.
ChatGPT was also used for pre-submission review and revision.
Separate checks used SymPy for exact algebra in degree five and
NumPy and SciPy for numerical tests of the meridian construction and
cubic inversion. The proofs in the paper do not require the scripts.

\end{document}